\documentclass[10pt,a4paper]{article}
\usepackage[margin=24mm,top=24mm,bottom=25mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,xcolor,hyperref,fancyhdr}
\definecolor{ink}{HTML}{143449}
\definecolor{accent}{HTML}{16676B}
\hypersetup{colorlinks=true,linkcolor=accent,citecolor=accent,urlcolor=accent,pdftitle={An exact correction to Guday--Sahin's bounded triple-count conjecture},pdfauthor={Daniel Cahill}}
\newtheorem{theorem}{Theorem}\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\card}[1]{\left|#1\right|}

\title{\color{ink}An exact correction to G\"uday--Sahin's\\ bounded triple-count conjecture}
\author{Daniel Cahill\\\small Independent researcher, Ireland}
\date{31 December 2026\\\small\color{accent}Manuscript for review}
\begin{document}
\maketitle
\begin{abstract}
G\"uday and Sahin conjectured a formula for the number of admitted coefficient products arising from a period-three conditional recurrence. We show that the formula is false in general and determine the exact count for every bound and total degree. The correction is half the count of numerically distinct triples whose residues modulo three coincide. In particular, we determine exactly when the conjectured formula holds and give the smallest counterexample. An explicit finite formula is derived by inclusion--exclusion. For context, an elementary determinant expansion explains the correct signs of the coefficient products and the sharp worst-case order of the associated constant-coefficient recurrence. These latter observations are not presented as a priority claim. The original conjecture, the exact correction and validity range, and the formal monomial correspondence are also checked in Lean 4. The supplementary explicit counts and recurrence observations have ordinary mathematical proofs.
\end{abstract}

\section{The conjecture and its correction}
The source is G\"uday and Sahin, \emph{Linear Recurrence Relations Satisfied by the General Conditional Sequences} \cite[Section 3.2, Conjecture 2]{guday}. Let $m,d$ be nonnegative integers with $3\mid d$ and $0\leq d\leq3m$. Write
\[
 X_{m,d}=\{(x,y,z)\in\{0,\ldots,m\}^3:x+y+z=d\}.
\]
Let $W=\card{X_{m,d}}$, and let $W^*$ count triples with pairwise distinct numerical coordinates. These are the functions $w_{3,m}(d)$ and $w^*_{3,m}(d)$ in the source. Its quantities $\mathcal A_d$ count the indexed coefficient products that satisfy
\begin{equation}\label{eq:admit}
 y\not\equiv x+1\pmod3,\qquad z\not\equiv x+2\pmod3.
\end{equation}
Write $A$ for this cardinality. As in the source's Example 5, products are formal row-labelled monomials, not distinct values after arbitrary numerical substitution. The distinct products also have distinct positive-integer values under the specialization assigning a separate prime to every positive lag of every row and assigning one to lag zero, by uniqueness of prime factorization. Let $E$ count triples in $X_{m,d}$ whose three residues modulo three coincide; let $E^*$ count those triples that additionally have pairwise distinct numerical coordinates.

The published conjecture asserted $A=W-W^*/2$. The numerical distinction between coordinates is not the same as distinction modulo three.

\begin{theorem}\label{thm:main}
For every $m,d\geq0$ with $3\mid d$ and $d\leq3m$,
\begin{equation}\label{eq:correct}
 A=\frac{W+E}{2}=W-\frac{W^*}{2}+\frac{E^*}{2}.
\end{equation}
The conjectured formula holds if and only if $d<9$ or $d+9>3m$. In particular, it holds for every $d$ when $m\leq5$, but fails for at least one $d$ for each $m\geq6$.
\end{theorem}
\begin{proof}
If two residues are equal to $t$, the remaining residue is $-2t\equiv t\pmod3$ because $x+y+z\equiv0\pmod3$. Thus the residues are either all equal or all distinct. Let $D$ denote the number of triples with all distinct residues, so $W=E+D$.

All triples with equal residues satisfy \eqref{eq:admit}. In the other class, given the residue of $x$, the pair of residues of $(y,z)$ is either $(x+1,x+2)$ or $(x+2,x+1)$ modulo three. Exactly the latter is admitted. Interchanging $y$ and $z$ bijects these two classes while preserving the bounds and total. Hence $A=E+D/2$.

The triples with distinct residues automatically have pairwise distinct numerical coordinates, so $W^*=D+E^*$. This proves \eqref{eq:correct}. All halves in the statement are integral: the distinct-residue classes occur in pairs, and the coordinate permutations act freely on triples counted by $W^*$ and $E^*$, placing them into orbits of size six.

It remains to determine when $E^*=0$. If an all-distinct equal-residue triple is sorted as $a<b<c$, then $b\geq a+3$, $c\geq a+6$, and $d\geq9$. Complementing each coordinate, $u\mapsto m-u$, preserves these properties and changes the total to $3m-d$, giving $3m-d\geq9$. Conversely, if $9\leq d\leq3m-9$ and $d=3h$, then $(h-3,h,h+3)$ is a bounded distinct equal-residue triple. Thus $E^*>0$ exactly on this closed range. The assertion follows.
\end{proof}

\begin{corollary}
The original conjecture is false. Its first failing value of $m$ is six, at $d=9$, with $A=25$ rather than the predicted $22$.
\end{corollary}
\begin{proof}
The existence of the six permutations of $(0,3,6)$ already proves strict failure from Theorem~\ref{thm:main}; the counts below also give the exact discrepancy.
\end{proof}
\begin{center}
\begin{tabular}{@{}lrrrrrrr@{}}\toprule
$(m,d)$ & $W$ & $W^*$ & $E$ & $E^*$ & $D$ & Predicted & Actual $A$\\\midrule
$(6,9)$ & 37 & 30 & 13 & 6 & 24 & 22 & 25\\\bottomrule
\end{tabular}
\end{center}

\section{Explicit counts for arbitrary parameters}
Define $f(s)=\binom{s+2}{2}$ for integers $s\geq0$ and $f(s)=0$ for $s<0$. For any $M\geq0$ and integer $s$ put
\[
 W_M(s)=\sum_{j=0}^3(-1)^j\binom{3}{j}f(s-j(M+1)).
\]
Stars and bars, followed by inclusion--exclusion over coordinates exceeding $M$, shows that $W_M(s)$ counts bounded triples with total $s$. For the original parameters, $W=W_m(d)$. If $d=3h$, equal-residue triples are uniquely written as
\[
 (x,y,z)=(t+3u,t+3v,t+3w),\qquad t\in\{0,1,2\},\quad t\leq m.
\]
Then $u+v+w=h-t$ and $0\leq u,v,w\leq\lfloor(m-t)/3\rfloor$. Consequently,
\begin{equation}\label{eq:explicit}
 A=\frac12\left(W_m(d)+\sum_{\substack{0\leq t\leq2\\t\leq m}}W_{\lfloor(m-t)/3\rfloor}(h-t)\right).
\end{equation}
This is an exact formula for all parameters, with the convention that impossible totals have count zero.

The original formula's error can also be expressed without enumerating distinct triples. Let $R$ be the number of choices of $a$ for which $(a,a,d-2a)$ is bounded. Then
\[
 R=\min(m,\lfloor d/2\rfloor)-\max(0,\lceil(d-m)/2\rceil)+1.
\]
The interval is nonempty since $a=h$ is eligible. Each repeat event (two prescribed coordinates equal) has cardinality $R$. Their pairwise and triple intersections all consist of $(h,h,h)$. Thus $W-W^*=3R-2$. Every repeated coordinate implies equality of residues at degree divisible by three, so $E-E^*=3R-2$ as well. The error is exactly $(E-3R+2)/2$.

A small exact arithmetic regression, which is not the universal proof, checked all $3{,}321$ parameter pairs with $0\leq m\leq80$ and $d\in\{0,3,\ldots,3m\}$ directly from the triples. It found exactly $2{,}850$ failures of the conjectured expression and no failures of \eqref{eq:correct} or \eqref{eq:explicit}.

\section{Context: signs and recurrence order}
The count concerns the monomials in the determinant method used in the original article. We record an explicit derivation to explain the residue condition and the signs. The existence of constant-coefficient recurrences for general conditional recurrences has earlier foundations in Panario et al.~\cite{panario}; monodromy and the Cayley--Hamilton theorem also give a degree bound. We do not claim priority for this background, or for the known refutation of Conjecture 1 in \cite{omega}.

For arbitrary positive integers $r,m$, let
\[
 q_n=\sum_{j=1}^m a_{n\bmod r,j}q_{n-j}\quad(n\geq m),\qquad a_{i,0}=1,
\]
with arbitrary real coefficients and initial values. For $0\leq i,l<r$ set
\[
 B_{il}(z)=\delta_{il}-\!\!\sum_{\substack{1\leq j\leq m\\ i-j\equiv l\ (\mathrm{mod}\ r)}}\!\!a_{i,j}z^j,
 \qquad Q_i(z)=\sum_{\substack{n\geq0\\n\equiv i\ (\mathrm{mod}\ r)}}q_nz^n.
\]
The formal power series vector $BQ$ is a polynomial vector $P$ of degree at most $m-1$: its coefficient at each $n\geq m$ is zero by the recurrence. The adjugate identity gives
\[
 \det(B)Q=\operatorname{adj}(B)P,
\]
whose right side has degree at most $(r-1)m+(m-1)=rm-1$ componentwise. Since $B(0)=I$, the constant coefficient of $\det(B)$ is one.

A lag vector $\ell=(\ell_0,\ldots,\ell_{r-1})\in\{0,\ldots,m\}^r$ contributes a determinant term exactly when
\[
 \sigma_\ell(i)=i-\ell_i\pmod r
\]
is a permutation of the residue classes. Let $p(\ell)$ count its positive lags. The term in the determinant is
\[
 (-1)^{p(\ell)}\operatorname{sgn}(\sigma_\ell)\prod_{i=0}^{r-1}a_{i,\ell_i}\,z^{\sum_i\ell_i}.
\]
A permutation has the same sum of residues as its domain, so $r\mid\sum_i\ell_i$. Writing $\det(B)=1-\sum_{s=1}^m A_{rs}z^{rs}$, coefficient comparison proves
\[
 q_n=\sum_{s=1}^m A_{rs}q_{n-rs}\qquad(n\geq rm).
\]
The sign of each product in $A_{rs}$ is therefore $(-1)^{p(\ell)+1}\operatorname{sgn}(\sigma_\ell)$.

In particular, at $r=3$ and permissible total degree the admissibility \eqref{eq:admit} is exactly the permutation criterion. Equal lag residues yield a translation, which is even; distinct admitted residues yield a transposition, which is odd. Hence the product signs are respectively $(-1)^{p(\ell)+1}$ and $(-1)^{p(\ell)}$. This specifies the signed monomial expression asked for in Open Problem 1 of \cite{guday}. The formula applies to the lag polynomial independently of the indexing typographical inconsistencies in its displayed Relation (12). Numeric signs of evaluated coefficients depend on the input rows.

\section{Sharpness of the uniform order}
For completeness, the order $rm$ cannot be reduced uniformly even if the recurrence is allowed to begin after an arbitrary finite prefix. Fix positive integers $r,m$ and put
\[
 s_n=\sum_{j=1}^m j^n,\qquad b_t=1+\mathbf{1}_{t\equiv0\ (\mathrm{mod}\ r)},\qquad q_n=b_ns_n.
\]
Let $X^m-\sum_{j=1}^m c_jX^{m-j}=\prod_{i=1}^m(X-i)$. Then $s_n=\sum_{j=1}^m c_js_{n-j}$ for $n\geq m$. Thus $q_n$ satisfies the original conditional recurrence using $a_{t,j}=b_tc_j/b_{t-j}$, extending $b$ periodically to all integers.

The generating function of this witness is
\[
 \sum_{n\geq0}q_nz^n=\sum_{j=1}^m\frac{1+\sum_{i=0}^{r-1}(jz)^i}{1-(jz)^r},
\]
The $j$th denominator has precisely the $r$ distinct roots $z=\zeta/j$, $\zeta^r=1$, all simple. The numerator at such a root equals $r+1$ for $\zeta=1$ and one otherwise. Terms with different $j$ have roots of different moduli, so none of these poles cancels in the sum. There are exactly $rm$ distinct poles.

An eventual constant-coefficient recurrence of order $L$ produces a rational generating function with denominator of degree at most $L$: multiplying by its lag polynomial leaves only finitely many residual coefficients. Therefore $L\geq rm$ in this example. In the comparison with the bound $r^2\lceil m/r\rceil$ quoted in \cite{guday}, strict uniform improvement is possible precisely when $r\nmid m$. If $r\mid m$, the requested strict improvement of Open Problem 2 cannot hold for all coefficient choices. We record this as an elementary companion observation, not an independently established priority claim.

\section*{Verification and scope}
The complete original bounded-triple count is represented by finite sets of natural triples, with the exact source congruences, all bounds, and a row-labelled exponent encoding of coefficient products. The central result, including both integer-half expressions in \eqref{eq:correct}, the exact failure range, and the literal universal refutation, is kernel checked in Lean 4.19.0 (commit \texttt{6caaee842e94}), with Mathlib pinned to \texttt{c44e0c8ee63ca166450922a373c7409c5d26b00b}. The supplied \texttt{Audit.lean} independently restates the original definitions and statements, and checks the five exact entries of the smallest counterexample. A clean replay from fresh source files and separate import passed at trust level zero. All fourteen axiom reports list only \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}; no assumed inequality or external arithmetic is used. See the accompanying source, pins, and replay log.

The inclusion--exclusion formulas in Section 2, the orbit-divisibility observation by six, the prime-specialization interpretation, and the recurrence-theoretic companion arguments in Sections 3--4 are ordinary mathematical proofs; no Lean verification is asserted for those supplementary statements. The conjecture and its mathematical correction have been independently checked. Research direction by Daniel Cahill; the proof and manuscript were developed with AI assistance.

\end{document}